\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Covering the plane by thin annuli},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\definecolor{inkblue}{RGB}{40,76,105}
\definecolor{softblue}{RGB}{226,235,243}
\definecolor{rust}{RGB}{170,80,40}

\title{Covering the plane by thin annuli}
\author{Vamshi Jandhyala}
\date{28 December 2026. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Let $D(\varepsilon)$ be the least density of a covering of the plane by translates of the closed annulus with radii $1-\varepsilon$ and $1$. A question asked in 2021 on Mathematics Stack Exchange and MathOverflow gives a
construction with $\limsup_{\varepsilon\to0}D(\varepsilon)\le\pi\sqrt{51\sqrt{17}-107}/16\approx1.99542$ and asks whether it is optimal. It is not. We give a periodic covering with
\[
\limsup_{\varepsilon\to0}D(\varepsilon)\le\frac{46\pi}{44+\sqrt{483}+\sqrt{43}}\approx1.99233 .
\]
The asker had no lower bound above~$1$ that holds uniformly as $\varepsilon\to0$. We prove that every covering has density at least $1.01$ when $\varepsilon\le10^{-4}$. For the construction, the covering, the lattice structure of the centres, the count per period and the resulting density inequality are formally verified in
Lean~4; the definition of density and the limit are not. The lower bound is not formalised.
\end{abstract}

\section{The question}

Fix a small $\varepsilon>0$ and let $A_\varepsilon=\{x\in\mathbb R^2:1-\varepsilon\le|x|\le1\}$. A covering of the plane by translates $A_\varepsilon+c$, $c\in C$, has (lower) density
\[
\liminf_{R\to\infty}\frac{|A_\varepsilon|\,\#\{c\in C:|c|\le R\}}{\pi R^2},
\]
the average number of times a point is covered. For a periodic family this is the number of annuli per fundamental cell times $|A_\varepsilon|$, divided by the area of the
cell~\cite[Chapter~1]{Rogers}. Let $D(\varepsilon)$ be the infimum of this lower density over all coverings, the centres counted with repetition. Every covering has density at least $1$; the question is by how much more. Theorem~\ref{thm:lower} bounds even this lower density. The proof of Theorem~\ref{thm:upper} gives an explicit bound at every width: for $0<\varepsilon\le1$ and $0<b\le\frac12$, with $X=2+\sqrt{1-b^2}+\sqrt{2b-b^2}$ and $\lambda=1-\varepsilon/2$, we have $D(\varepsilon)\le2\pi(1+b)/X+4\pi\varepsilon/(X\lambda)$ (Section~\ref{sec:upper}).

In February 2021 the user RavenclawPrefect asked for the asymptotic value of $D(\varepsilon)$ on Mathematics Stack Exchange~\cite{MSE}, and in July 2021 on MathOverflow~\cite{MO}. The idea is that a row of annuli whose centres run densely along a
segment $\sigma$ covers, as $\varepsilon\to0$, the set of points at distance exactly $1$ from some point of $\sigma$. The asker placed segments of length $2$ in staggered columns and
optimised the overlap, reaching
\[
\limsup_{\varepsilon\to0}D(\varepsilon)\le\frac{\pi\sqrt{51\sqrt{17}-107}}{16}=1.99542\ldots,
\]
and asked whether this is optimal and for lower bounds, having none above $1$ uniform in $\varepsilon$. As of 28 December 2026 neither post has an answer.

\begin{theorem}\label{thm:upper}
For every $0<b\le\frac12$,
\[
\limsup_{\varepsilon\to0}D(\varepsilon)\le\frac{2\pi(1+b)}{2+\sqrt{1-b^2}+\sqrt{2b-b^2}} .
\]
At $b=1/22$ the right side is $46\pi/(44+\sqrt{483}+\sqrt{43})=1.99233\ldots$, below the asker's value.
\end{theorem}

Numerically, the best $b$ in this family is $b_*=0.0455394\ldots$, with density $1.99233273\ldots$; the density at $b=1/22$ exceeds it by less than $10^{-7}$. Nothing below depends on these two numerical facts.

\begin{theorem}\label{thm:lower}
For every $0<\varepsilon\le10^{-4}$, every covering of the plane by translates of $A_\varepsilon$ has density at least $1.01$.
\end{theorem}

So the limiting density, if it exists, lies in $[1.01,\,1.99234]$. Theorem~\ref{thm:upper} is proved in Section~\ref{sec:upper} and Theorem~\ref{thm:lower} in Section~\ref{sec:lower}.

\paragraph{The idea of the construction.} The asker's columns of segments leave no gaps. If the columns are moved slightly apart, a small gap opens beside each end of every
segment, straddling its level. A short vertical segment placed beside the segment ends, halfway between two consecutive levels of a column, serves the gaps at both levels at the same
time. The extra length is $4b$ per period, and the saving in width pays for it.

\section{The construction}\label{sec:upper}

Throughout, $0\le b\le\frac12$ and
\[
f(t)=\sqrt{1-t^2},\quad g(t)=\sqrt{2t-t^2}=f(1-t),\quad a=1+f(b),\quad X=1+a+g(b)=2+f(b)+g(b).
\]
The \emph{segment system} $\Sigma_b$ consists of, for all integers $j,k$,
\begin{itemize}
\item the horizontal segment of half-length $1$ centred at $(jX,\;j+2k)$, and
\item the two vertical segments of half-length $b$ centred at $(jX\pm a,\;j+4k+1)$.
\end{itemize}
Column $j$ has its horizontal segments at the levels $j+2k$, so neighbouring columns alternate. Each vertical segment sits halfway between the levels $j+4k$ and $j+4k+2$ of its column,
and every level of the column has exactly one vertical segment on each side, either above or below it (Figure~\ref{fig:system}). The system is invariant under translation by $(X,1)$ and
$(0,4)$; one period, of area $4X$, contains two horizontal and two vertical segments, of total length $4+4b$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05]
  \def\X{3.297}\def\a{1.999}\def\b{0.32}
  \foreach \j in {0,1,2}{
    \foreach \k in {-1,0,1}{
      \pgfmathsetmacro{\y}{mod(\j,2)+2*\k}
      \draw[inkblue,line width=1.3pt] ({\j*\X-1},\y) -- ({\j*\X+1},\y);
      \fill[inkblue] ({\j*\X},\y) circle (1.2pt);
    }
  }
  \foreach \j/\h in {0/1,1/2,1/-2,2/-1,2/3}{
    \foreach \s in {-1,1}{
      \pgfmathsetmacro{\xx}{\j*\X+\s*\a}
      \draw[rust,line width=1.3pt] (\xx,{\h-\b}) -- (\xx,{\h+\b});
    }
  }
  \draw[densely dotted,gray] (0,-2.6) -- (0,3.4);
  \draw[densely dotted,gray] (\X,-2.6) -- (\X,3.4);
  \draw[<->] (0,-2.75) -- node[below]{$X$} (\X,-2.75);
  \draw[<->] (0,1.55) -- node[above]{$a$} (\a,1.55);
  \node[rust,right] at ({\a+0.05},0.62) {$2b$};
\end{tikzpicture}
\caption{Three columns of the system $\Sigma_b$ (here with $b$ drawn larger than $1/22$ for visibility). Horizontal segments of length $2$ (blue) sit at alternating integer levels in neighbouring columns. Each short vertical segment (rust) lies halfway between two
levels of its own column, at horizontal distance $a$ from it, and serves the gap next to each of those two levels. The vertical segments level with a horizontal segment belong to the neighbouring column.}
\label{fig:system}
\end{figure}

\begin{theorem}\label{thm:cover}
Every point of the plane is at distance exactly $1$ from some point of $\Sigma_b$.
\end{theorem}

We use three facts about $f$ and $g$, each checked by squaring.
\begin{enumerate}
\item[(F1)] For $b\le t\le1-b$, $f(t)+g(t)\ge f(b)+g(b)$. Indeed with $w=t(1-t)$ we have $f(t)^2+g(t)^2=1+2w$ and $f(t)g(t)=\sqrt{w(2+w)}$, both increasing in $w$, and $t(1-t)\ge
b(1-b)$ on this interval.
\item[(F2)] For $0\le t\le b\le1$, $g(b)-g(t)\le g(b-t)$, because $(g(t)+g(b-t))^2\ge g(t)^2+g(b-t)^2=g(b)^2+2t(b-t)$.
\item[(F3)] For $0\le c\le1$, $f(g(c))=1-c$.
\end{enumerate}

\begin{proof}
First, a point at vertical distance $t\le1$ from the centre line of a horizontal segment of half-length $1$ centred at $(c,L)$, and with $|x-c|\le1+f(t)$, is at distance $1$ from the segment:
take the point $(x-f(t),L)$ if $x\ge c$ and $(x+f(t),L)$ if $x<c$, which lies on the segment.

Let $p=(x,y)$. Choose the column $j$ with $jX\le x<(j+1)X$ and let $m=\lfloor y\rfloor$. Of $m$ and $m+1$, one has the parity of $j$ and the other the parity of $j+1$; call them $L$ and $L'$,
so that $L$ is a level of column $j$, $L'$ is a level of column $j+1$, $|y-L|=t$ and $|y-L'|=1-t$ with $0\le t\le1$. By the remark above, $p$ is covered unless
\begin{equation}\label{eq:gap}
1+f(t)<x-jX\quad\text{and}\quad 1+g(t)<(j+1)X-x ,
\end{equation}
using $f(1-t)=g(t)$. Adding, $f(t)+g(t)<X-2=f(b)+g(b)$, so by (F1) either $t<b$ or $1-t<b$.

Suppose $t<b$; the other case is the mirror image, with column $j+1$ and its vertical segment to the left. Let $d=x-jX$. From~\eqref{eq:gap}, $d-a>f(t)-f(b)\ge0$ and $d-a<X-1-g(t)-a=g(b)-g(t)\le
g(b-t)$ by (F2). Since $g\le1$ we have $0\le d-a\le1$, so $r=f(d-a)$ satisfies $(d-a)^2+r^2=1$, and since $f$ decreases, (F3) gives $r\ge f(g(b-t))=1-b+t$. The level $L$ has a vertical segment on its right, centred at
$(jX+a,L+\sigma)$ with $\sigma=\pm1$. The point $q=(jX+a,\;y+\sigma r)$ is at distance exactly $1$ from $p$, and
\[
|y+\sigma r-(L+\sigma)|\le|y-L|+(1-r)\le t+(b-t)=b ,
\]
so $q$ lies on that segment.
\end{proof}

\paragraph{From segments to annuli.} Let $0<\varepsilon\le1$ and $\lambda=1-\varepsilon/2$. Scale $\Sigma_b$ by $\lambda$ and sample each scaled segment, endpoints included, at
$n+1$ equally spaced points, where $n=\lceil2\lambda/\varepsilon\rceil$ for horizontal segments and $n=\lceil2\lambda b/\varepsilon\rceil$ for vertical ones. Every point of the
scaled system is then within $\varepsilon/2$ of a sample. Given a point $p$, Theorem~\ref{thm:cover} applied to $p/\lambda$ gives a point of the scaled system at distance exactly $\lambda$
from $p$, and the sample $c$ nearest to that point (not necessarily nearest to $p$) satisfies $|\,|p-c|-\lambda\,|\le\varepsilon/2$, that is, $1-\varepsilon\le|p-c|\le1$. So the annuli centred at the samples cover the plane.

The samples form a finite set $F$ translated by the lattice $\lambda\mathbb Z(X,1)+\lambda\mathbb Z(0,4)$, of covolume $4X\lambda^2$, with
$|F|\le2(\lceil2\lambda/\varepsilon\rceil+1)+2(\lceil2\lambda b/\varepsilon\rceil+1)\le(4+4b)\lambda/\varepsilon+8$. Since $|A_\varepsilon|=\pi\varepsilon(2-\varepsilon)=2\pi\varepsilon\lambda$,
the density is at most
\[
\frac{|F|\cdot 2\pi\varepsilon\lambda}{4X\lambda^2}\le\frac{2\pi(1+b)}{X}+\frac{4\pi\varepsilon}{X\lambda},
\]
which proves Theorem~\ref{thm:upper}. At $b=1/22$, $f(b)=\sqrt{483}/22$ and $g(b)=\sqrt{43}/22$, so $2\pi(1+b)/X=46\pi/(44+\sqrt{483}+\sqrt{43})$. From
$\sqrt{483}>21.977$, $\sqrt{43}>6.557$ and $\sqrt{17}>4.1231$ one gets $46/(44+\sqrt{483}+\sqrt{43})<0.635<\sqrt{51\sqrt{17}-107}/16$.

\begin{remark}
At $b=0$ the vertical segments are points and $X=3$: the density is $2\pi/3$, that of the asker's second construction (the first has density $\pi$). The asker's best construction overlaps the columns vertically instead; the
two ideas do not obviously combine.
\end{remark}

\section{The lower bound}\label{sec:lower}

\subsection{Reduction to periodic coverings}
We first prove the theorem for coverings periodic under a lattice $\Lambda$ with finitely many centres per period; a periodic covering with infinitely many has infinite density. For such a
covering with finitely many centres per period the density equals the average multiplicity $\langle \Phi\rangle$ over a period, with $\Phi$ as below.

Now take any covering with centre set $C$, write $N(R)=\#\{c\in C:|c|\le R\}$ and $\Phi$ for its multiplicity, and assume every $N(R)$ is finite (otherwise the density is infinite). Each annulus
lies within distance $1$ of its centre, so
\[
|A_\varepsilon|\,N(R-1)\le\int_{|x|\le R}\Phi\le|A_\varepsilon|\,N(R+1).
\]
Fix $H>4$. For a square $Q$ of side $H-4$, the annuli whose centres lie within distance $1$ of $Q$ cover $Q$. Repeated with period $(H-4)\mathbb Z^2$ they form a periodic covering, which by
the periodic case has at least $1.01(H-4)^2/|A_\varepsilon|$ annuli per period. The originally selected annuli all lie in the concentric square of side $H$, so $\int \Phi\ge1.01(H-4)^2$ over every square of side $H$.
Pack disjoint squares of side $H$ into the disc of radius $R$; as $R\to\infty$ they fill a fraction of its area tending to $1$. Hence
$\liminf_R|A_\varepsilon|N(R)/(\pi R^2)\ge1.01(1-4/H)^2$, since $\int_{|x|\le R-1}\Phi\le|A_\varepsilon|N(R)$ and $(R-1)^2/R^2\to1$. Letting $H\to\infty$ proves the theorem.

\subsection{Setting up}
Fix a covering periodic under a lattice $\Lambda$, with finitely many centres per period, and write $\langle\cdot\rangle$ for the average over a period and $\|\cdot\|_2$ for the corresponding $L^2$ norm. Put $s=1-\varepsilon$,
$\alpha=|A_\varepsilon|=\pi(1-s^2)$ and $S=\alpha^{-1}\mathbf 1_{A_\varepsilon}$, a probability density. Let $\Phi(x)=\sum_y\alpha S(x-y)$ be the multiplicity, a sum over the centres $y$ with repetition. Then $\Phi\ge1$
is integer-valued, and we write $\langle \Phi\rangle=1+\delta$. Suppose, for a contradiction, that $\delta\le1/100$.

Give each centre the mass $m_y=\int\alpha S(x-y)/\Phi(x)\,dx\in[0,\alpha]$. Let $\mu=\sum_ym_y\delta_y$ and $h=S*\mu$. Each point $x$ distributes total mass $1$ among the annuli containing it, so the
masses per period sum to the area of a period. Hence
\[
0\le h\le \Phi,\qquad \langle h\rangle=1,\qquad \langle(h-1)_+\rangle=\langle(1-h)_+\rangle\le\delta,
\]
and every closed disc satisfies $\mu(B(x,R))\le\pi(R+1)^2$, since all the mass it collects comes from $B(x,R+1)$.

Let $M=(e^{2i\arg x}S)*\mu$. Where $\Phi=1$ only one annulus contains $x$, so $|M|=h\le\Phi=1$ and $\min(1,|M|)=h$ there. The set $\{\Phi\ge2\}$ has measure at most $\delta$ and $\langle \Phi-h\rangle=\delta$, so $\langle h\mathbf 1_{\Phi=1}\rangle=\langle\mathbf 1_{\Phi=1}\rangle-\langle(\Phi-h)\mathbf 1_{\Phi=1}\rangle\ge(1-\delta)-\delta$ and
\begin{equation}\label{eq:M}
\langle\min(1,|M|)\rangle\ge\langle h\mathbf 1_{\Phi=1}\rangle\ge1-2\delta .
\end{equation}

\subsection{A Hessian estimate}
For a real periodic $\varphi\in L^2$ let $u$ be the periodic solution of $\Delta u=\varphi-\langle \varphi\rangle$ and put $T\varphi=u_{11}-u_{22}+2iu_{12}$. On Fourier coefficients $T$ multiplies by
$(\xi_1+i\xi_2)^2/|\xi|^2$ at $\xi\ne0$ and by $0$ at $\xi=0$, so
\begin{equation}\label{eq:parseval}
\|T\varphi\|_2^2=\langle \varphi^2\rangle-\langle \varphi\rangle^2 .
\end{equation}

\begin{lemma}\label{lem:hessian}
If $\varphi\in L^2$ is periodic, $\varphi\ge0$ and $\kappa=\langle \varphi\rangle\le1$, then $\langle\min(1,|T\varphi|)\rangle\le \kappa\,(1+\log(1/\kappa))$, where the right side is read as $0$ when $\kappa=0$.
\end{lemma}

The first part of the proof is the periodic form of \v{S}ver\'ak's argument that the determinant restricted to positive definite matrices is quasiconvex~\cite{Sverak,MS}; it is the contact-set argument of Alexandrov, Bakelman and Pucci. The truncation and integration that follow turn it into the bound we need. We have not found the resulting inequality for the Beurling--Ahlfors transform of a nonnegative function stated elsewhere.

\begin{proof}
If $\kappa=0$ then $\varphi=0$ almost everywhere and $T\varphi=0$. Otherwise, nonnegative smooth periodic mollifications $\varphi_n$ have mean $\kappa$ and converge to $\varphi$ in $L^2$, so $T\varphi_n\to T\varphi$ in $L^2$ by~\eqref{eq:parseval} and $\min(1,|T\varphi_n|)\to\min(1,|T\varphi|)$ in $L^1$; hence we may take $\varphi$ smooth and $\kappa>0$. For $t>\kappa$ let $v(x)=\frac12(t-\kappa)|x|^2-2u(x)$ and $E=\{x:D^2v(x)\succeq0\}$. Since $D^2u=\frac12(\varphi-\kappa)I+Y$ with $Y$ symmetric, trace-free and of eigenvalues $\pm\frac12|T\varphi|$, the eigenvalues of $D^2v$ are $t-\varphi\pm|T\varphi|$. The map $\nabla v$ is smooth and $E$ is closed. For each
$\eta\in\mathbb R^2$ the function $v(x)-\eta\cdot x$ attains its minimum, at a point of $E$, so $\nabla v(E)=\mathbb R^2$. Since $\nabla v(x+\ell)=\nabla v(x)+(t-\kappa)\ell$ for $\ell\in\Lambda$, the set $E$ is $\Lambda$-periodic and $\nabla v$ induces a map from $E/\Lambda$ onto the torus $\mathbb R^2/(t-\kappa)\Lambda$,
of area $(t-\kappa)^2$ times that of a period. The area formula~\cite[Section~3.3]{EG} applied on a half-open fundamental domain, followed by projection to the torus (which does not increase area), gives
$(t-\kappa)^2\le\langle\mathbf 1_E\det D^2v\rangle$. On $E$ we have $0\le t-\varphi\le t$, so $\det D^2v\le t^2-|T\varphi|^2$ and $|T\varphi|\le t$. Hence $(t-\kappa)^2\le\langle\mathbf 1_E(t^2-|T\varphi|^2)\rangle\le\langle(t^2-|T\varphi|^2)_+\rangle=t^2-\langle\min(t^2,|T\varphi|^2)\rangle$, and therefore (the case $t=\kappa$ following by continuity)
\[
\langle\min(t^2,|T\varphi|^2)\rangle\le t^2-(t-\kappa)^2=2t\kappa-\kappa^2\qquad(t\ge \kappa).
\]
For $z\ge0$, $2\min(1,z)=\min(1,z^2)+\int_0^1\min(1,z^2/\tau^2)\,d\tau$. Bounding the integrand by $1$ for $\tau<\kappa$ and by $(2\tau \kappa-\kappa^2)/\tau^2$ for $\tau\ge \kappa$,
\[
2\langle\min(1,|T\varphi|)\rangle\le(2\kappa-\kappa^2)+\kappa+\int_\kappa^1\Big(\frac{2\kappa}\tau-\frac{\kappa^2}{\tau^2}\Big)d\tau=2\kappa\,(1+\log(1/\kappa)). \qedhere
\]
\end{proof}

The operator $T$ is the periodic analogue of the (conjugate) Beurling--Ahlfors transform. Apply the lemma to $(h-1)_+$ and $(1-h)_+$, which are bounded and have means at most $\delta$, and use that $\kappa(1+\log(1/\kappa))$ increases on $[0,1]$ and $z\mapsto\min(1,|z|)$ is subadditive:
\begin{equation}\label{eq:Th}
\langle\min(1,|Th|)\rangle\le2\delta\,(1+\log(1/\delta)).
\end{equation}

\subsection{A radial identity}
Let $B=\pi^{-1}\mathbf 1_{|x|\le1}$ and define the radial function $P(r)=\int_r^1 2S(\tau)\,\tau^{-1}d\tau$ for $r\le1$ and $P=0$ for $r>1$, where $S(\tau)$ is the radial profile of $S$. Then $P$ is the
mixture of the normalised discs of radius $\tau$ with weights $2\pi\tau S(\tau)\,d\tau$, so $\int P=1$ and $0\le P\le s^{-2}B$. Let $p=P*\mu$, so $\langle p\rangle=1$.

Let $w$ be the radial function vanishing for $r\ge1$ with $w'(r)=-rP(r)/2$. Its radial and tangential second derivatives are $S-P/2$ and $-P/2$, and its gradient is continuous, so these give its weak
Hessian. Its trace is $S-P$ and $w_{11}-w_{22}+2iw_{12}=e^{2i\arg x}S(x)$. Here $P$ is constant for $r\le s$, so $w$ is $C^1$ with bounded weak second derivatives and compact support, and $D^2(w*\mu)=(D^2w)*\mu$ weakly. The function $w*\mu$ is $\Lambda$-periodic and $h-p$ has mean $0$. Thus $w*\mu$ solves $\Delta u=h-p$ periodically, and such a solution is unique up to an additive constant. Hence
\begin{equation}\label{eq:identity}
M=T(h-p).
\end{equation}
By \eqref{eq:M}, \eqref{eq:Th}, \eqref{eq:identity}, subadditivity, Cauchy--Schwarz and \eqref{eq:parseval},
\begin{equation}\label{eq:chain}
1-2\delta-2\delta(1+\log(1/\delta))\le\langle|Tp|\rangle\le\sqrt{\langle p^2\rangle-1}.
\end{equation}

\subsection{A lens inequality}
Let $\nu$ be the uniform probability measure on the unit circle, $k(r)=2-\frac12(1-r^2)-\frac14(1-r^2)^2$ and $K=\pi^{-1}k(|x|)\mathbf 1_{|x|\le1}$, so $\int K=5/3$.

\begin{lemma}\label{lem:lens}
$B*B\le\nu*K$ pointwise.
\end{lemma}

\begin{proof}
At separation $\rho\ge2$ the left side is $0$, and at $\rho=0$ it is $1/\pi$ against $2/\pi$. For $0<\rho<2$ put $\theta_0=\arccos(\rho/2)$. The lens of two unit discs has area $2\theta_0-\rho\sin\theta_0$, so
$\pi^2(B*B)(\rho)=2\theta_0-\rho\sin\theta_0$. A point $e^{i\theta}$ of the circle lies in the disc of radius $1$ about $(\rho,0)$ exactly when $|\theta|\le\theta_0$, and then $1-|e^{i\theta}-(\rho,0)|^2=z=2\rho\cos\theta-\rho^2$.
So $\pi^2(\nu*K)(\rho)=\int_0^{\theta_0}(2-z/2-z^2/4)\,d\theta$. Using $\cos\theta_0=\rho/2$,
$\int_0^{\theta_0}z=2\rho\sin\theta_0-\rho^2\theta_0$ and $\int_0^{\theta_0}z^2=(2\rho^2+\rho^4)\theta_0-3\rho^3\sin\theta_0$, and the difference is
\[
\pi^2\big(\nu*K-B*B\big)(\rho)=\tfrac14\rho^3\,(3\sin\theta_0-\rho\,\theta_0)=\tfrac14\rho^3\,(3\sin\theta_0-2\theta_0\cos\theta_0)\ge0,
\]
since $\tan\theta_0\ge\theta_0$.
\end{proof}

For positive width let $K_\varepsilon=\pi^{-1}\big(k(\min(|x|,1))+2\varepsilon\big)\mathbf 1_{|x|\le1+\varepsilon}$. As $0\le k'\le2$ on $[0,1]$, $|x-x'|\le\varepsilon$ implies $K(x)\le K_\varepsilon(x')$. Coupling
$\nu$ with $S$ by angle (the two points are within $\varepsilon$), Lemma~\ref{lem:lens} gives
\begin{equation}\label{eq:PP}
P*P\le s^{-4}B*B\le s^{-4}\,S*K_\varepsilon .
\end{equation}

\subsection{The contradiction}
Let $q=K_\varepsilon*\mu$. Then $\langle q\rangle=C_\varepsilon=\frac53+2((1+\varepsilon)^2-1)+2\varepsilon(1+\varepsilon)^2$, and $0\le q\le L_\varepsilon=(2+2\varepsilon)(2+\varepsilon)^2$ by the disc bound on $\mu$.
For bounded, compactly supported, even kernels $U,V$ the period average of $(U*\mu)(V*\mu)$ is $|Q|^{-1}\sum_{y\in Q}\sum_zm_ym_z(U*V)(y-z)$, with $Q$ a half-open fundamental domain and $z$ over all centres. So by~\eqref{eq:PP}
\[
\langle p^2\rangle\le s^{-4}\langle hq\rangle\le s^{-4}\big(\langle q\rangle+\langle(h-1)_+q\rangle\big)\le s^{-4}(C_\varepsilon+L_\varepsilon\delta).
\]
The right side increases with $\varepsilon$ and $\delta$. At $\varepsilon=10^{-4}$ and $\delta=10^{-2}$ it gives
\[
\langle p^2\rangle-1\le\frac{22430480030180597}{29988001799880003}<\frac34 .
\]
The left side of~\eqref{eq:chain} decreases in $\delta$ on $[0,10^{-2}]$ and at $\delta=10^{-2}$ equals $1-0.02(2+\log100)>347/400$, using $\log100<37/8$. As $(347/400)^2>3/4$, \eqref{eq:chain} fails. So
$\delta>1/100$, which proves Theorem~\ref{thm:lower}. The margin is small ($0.8679$ against $0.8649$): for these constants the loss $2\delta(2+\log(1/\delta))$ uses up the gap near $\delta\approx0.0102$, so the argument cannot give much more than $1.01$.

\section{Verification}

{\sloppy The Lean~4 files \texttt{LeanProofs/ThinRings/Cover.lean} and \texttt{Annuli.lean} (Mathlib v4.36.0) prove, with only the standard axioms:
Theorem~\ref{thm:cover} for all $0\le b\le\frac12$ (\texttt{ThinRings.covers}); for each $0<b\le\frac12$ and $0<\varepsilon\le1$, that the annuli about the sampled centres cover the plane
(\texttt{annuli\_cover}); that every centre lies in $F+\lambda\mathbb Z(X,1)+\lambda\mathbb Z(0,4)$ for an explicit finite set $F$ (\texttt{centres\_periodic}) with the stated bound on $|F|$
(\texttt{card\_F\_le}); the inequality $|F|\cdot|A_\varepsilon|/(4X\lambda^2)\le2\pi(1+b)/X+4\pi\varepsilon/(X\lambda)$ (\texttt{density\_bound}); and the closed form and comparison at $b=1/22$
(\texttt{value\_at\_b}, \texttt{beats\_conjecture}). \texttt{ThinRings.headline} states, at $b=1/22$ and each fixed $\varepsilon$, three of these together: the covering, the density inequality with the closed form, and the comparison. The Lean proof follows Section~\ref{sec:upper}
step by step. Twelve planted false variants (wider columns, shorter or displaced segments, a lower leading constant, a wrong closed form, one horizontal segment missing from the period, too few sample points, a wrong scale factor, a narrower annulus, a wrong lattice vector) are each
rejected. Not formalised: the definition of density, the fact that the density of a family of distinct centres contained in $F+\Lambda$ is at most $|F|\cdot|A_\varepsilon|/\mathrm{covol}(\Lambda)$, the covolume
$4X\lambda^2$, and the passage to $\varepsilon\to0$; these are elementary. Theorem~\ref{thm:lower} is not formalised: it uses Fourier multipliers on the torus and the area formula, which would
need substantial new formal infrastructure. Its proof, found by Codex, was checked line by line by two other AI models (Claude Opus and Claude Fable) and by a Codex referee; the author has not checked it independently. Only the final rational inequality at $\varepsilon=10^{-4}$, $\delta=10^{-2}$ is machine-checked, by exact arithmetic; the monotonicity in $\varepsilon$ and $\delta$ is argued in the text.\par}

\section*{Acknowledgements and AI use}
The question and the asker's constructions are due to RavenclawPrefect. The mathematics, the programs and the text were produced with AI assistance. OpenAI's Codex found
the paired-gap construction and the proof of Theorem~\ref{thm:lower}. Anthropic's Claude (Opus 5.5) checked both proofs, replaced a concavity argument by the identity in (F1), wrote the Lean proof and
drafted the text. The author takes responsibility for the content.

\end{document}